\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\renewcommand{\det}{\operatorname{det}}
\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\cinv}{cinv}
\DeclareMathOperator{\Des}{Des}
\DeclareMathOperator{\Bij}{Bij}
\DeclareMathOperator{\ChowRank}{ChowRank}
\newcommand{\bChowRank}{\underline{\operatorname{ChowRank}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\title[Border Chow Rank of Inversion-Weighted $q$-Permanents]{Super-Exponential Border Chow Rank of Inversion-Weighted $q$-Permanents over Arbitrary Fields}

\author{Rongyu Xu}
\address{Johns Hopkins University, Baltimore, MD 21218, USA}
\email{rxu37@jh.edu}

\date{20 December 2026}


\begin{document}

\begin{abstract}
For an $n \times n$ matrix $X$ of commuting indeterminates over a field $K$ and a scalar $q \in K$, the inversion-weighted $q$-permanent $P_n^{(q)}(X) = \sum_{\sigma \in S_n} q^{\operatorname{inv}(\sigma)} \prod_{i=0}^{n-1} x_{i,\sigma(i)}$ interpolates algebraically among the diagonal monomial ($q=0$), the permanent ($q=+1$), and the determinant ($q=-1$). Whereas the $k$-th partial-derivative spaces of $\operatorname{perm}_n$ and $\operatorname{det}_n$ collapse to dimension $\binom{n}{k}^2$, we prove that over every field $K$ of arbitrary characteristic and for every $q \in K \setminus \{0,+1,-1\}$ (including roots of unity of order $\ge 3$ and characteristic-$2$ fields with $|K| \ge 4$), the geometric border Chow rank satisfies
\[
\log_2 \underline{\operatorname{ChowRank}}_K\bigl(P_n^{(q)}\bigr) \;\ge\; \tfrac{1}{2} n \log_2 n - \tfrac{1}{2} n \log_2 \log_2 n - O(n),
\]
matching the $\frac{1}{2} n \log_2 n$ ordinary partial-derivative ceiling with zero prime or higher cyclotomic exceptions. A grouped interlacing guard diagonalization over $\mathbb{Z}[q]$ with diagonal entries $\pm q^{E}(q^2-1)^k$ also bounds partitioned ROABP width, has a localized $3$-spaced $L=1$ variant (extending to descent-weighted permanents even at $q=1$), and yields explicit thresholds ($n \ge 97$ against $2^{n-1}$; $n \ge 100$ against $2^n - 1$). We also determine $\dim_K \partial^2 P_n^{(q)} = \binom{n}{2}^2 + (\binom{n}{2}-n)^2$ ($n \ge 3$) and $\dim_K \partial^3 P_6^{(q)} = 660$ ($\operatorname{char}\neq 2$) vs.\ $656$ ($\operatorname{char}=2$); either third-order dimension yields $\underline{\operatorname{ChowRank}}_K(P_6^{(q)}) \ge 33 > 32 = 2^5$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

A central question in algebraic complexity theory and algebraic combinatorics is to understand the sharp structural transition separating the permanent and determinant from generic weighted permutation polynomials under linear-algebraic lower-bound methods. In particular, the method of partial derivatives of Nisan and Wigderson~\cite{NisanWigderson1996} and apolarity / catalecticant flattenings~\cite{LandsbergTeitler2010,Shafiei2015,Guan2015} yield strong lower bounds on generic forms and on certain explicit polynomials (such as elementary symmetric polynomials; see also the survey~\cite{ShpilkaYehudayoff2010}), yet stall well below known upper bounds for the permanent $\perm_n(X) = \sum_{\sigma \in S_n} \prod_{i=0}^{n-1} x_{i,\sigma(i)}$. Writing $\ChowRank_K(F)$ for the ordinary exact Chow rank (product rank, i.e., the minimal top fan-in of a homogeneous depth-$3$ $\Sigma\Pi\Sigma$ circuit) of a degree-$n$ homogeneous polynomial $F$ and $\bChowRank_K(F)$ for its geometric border Chow rank over an algebraic closure $\overline{K}$, Glynn's signed polarization~\cite{Glynn2010} gives $\ChowRank_K(\perm_n) \le 2^{n-1}$ whenever $\operatorname{char}(K) \neq 2$, and Ryser's inclusion--exclusion formula~\cite{Ryser1963} gives $\ChowRank_K(\perm_n) \le 2^n - 1$ over every field $K$ (including characteristic $2$). By contrast, because every nonzero $k$-th order partial derivative of $\perm_n$ or $\det_n$ is (up to sign) a complementary $(n-k) \times (n-k)$ subpermanent or minor, we have $\dim_K \partial^k \perm_n = \dim_K \partial^k \det_n = \binom{n}{k}^2$, so the ordinary partial-derivative method yields only $\bChowRank_K(\perm_n) \ge \binom{n}{\lfloor n/2 \rfloor} \sim \sqrt{2/(\pi n)}\,2^n$.

To isolate the exact parameter locus of this partial-derivative collapse on the same permutation-monomial support, we study the one-parameter affine family of \emph{inversion-weighted $q$-permanents} (also termed quantum permanents, quantum determinants in commuting variables, or $\mu$-permanents in matrix theory, combinatorics, and complexity~\cite{BapatLal1994,daFonseca2005,KonvalinkaPak2007,HungKuo2023}). Indexing rows, columns, and permutations $S_n$ on $\{0,1,\dots,n-1\}$, for a field $K$, a scalar $q \in K$, and an $n \times n$ matrix $X = (x_{i,j})_{0 \le i,j \le n-1}$ of commuting indeterminates, define
\begin{equation}
\label{eq:qperm-def}
P_n^{(q)}(X) \;:=\; \sum_{\sigma \in S_n} q^{\inv(\sigma)} \prod_{i=0}^{n-1} x_{i,\sigma(i)} \;\in\; K[X]_n,
\end{equation}
where $\inv(\sigma) := |\{(a,b) : 0 \le a < b \le n-1,\ \sigma(a) > \sigma(b)\}|$ is the inversion number of $\sigma \in S_n$. Specializing $q$ recovers three classical forms along the affine line $\mathbb{A}^1_K$ (with the convention $0^0 = 1$):
\[
P_n^{(0)}(X) \;=\; \prod_{i=0}^{n-1} x_{i,i},
\qquad
P_n^{(+1)}(X) \;=\; \perm_n(X),
\qquad
P_n^{(-1)}(X) \;=\; \det_n(X).
\]
Notice that in every characteristic, the non-degenerate parameter set $K \setminus \{0,+1,-1\}$ is nonempty if and only if $|K| \ge 4$ (when $\operatorname{char}(K) = 2$, $+1$ and $-1$ coincide, so $K \setminus \{0,+1,-1\} = K \setminus \{0,1\}$, which is nonempty for every field of characteristic $2$ with $|K| \ge 4$, such as $\mathbb{F}_4$ and $\mathbb{F}_8$).

Our main results establish that the partial-derivative collapse of $P_n^{(q)}$ is confined strictly to $q \in \{0,+1,-1\}$: over \emph{every} field $K$ of arbitrary characteristic and at \emph{every} $q \in K \setminus \{0,+1,-1\}$---with zero prime exclusions and zero higher root-of-unity exceptions---both the partial-derivative dimension at $k = \frac{n}{2} - O(n/\log n)$ and the geometric border Chow rank $\bChowRank_K(P_n^{(q)})$ satisfy the super-exponential lower bound $2^{\frac{1}{2} n \log_2 n - \frac{1}{2} n \log_2 \log_2 n - O(n)}$, matching the $\frac{1}{2} n \log_2 n$ leading-exponent ceiling of the ordinary partial-derivative (catalecticant) method.

\subsection{Related work and positioning}

Several lines of research closely surround $P_n^{(q)}$ and the rank of inversion-weighted matching matrices:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Complexity of quantum permanents and immanants}: Hung and Kuo~\cite{HungKuo2023} studied the exact same inversion-weighted polynomial $P_n^{(q)}(X)$ (termed the quantum determinant in commuting variables) and proved worst-case counting complexity hardness (such as $\mathsf{Mod}_p\mathsf{P}$-hardness) at roots of unity; our results complement their Turing/counting hardness by proving unconditional algebraic lower bounds on geometric border Chow rank and partitioned ROABP width for \emph{all} $q \notin \{0,\pm 1\}$, including every root of unity of order $\ge 3$. B\"urgisser~\cite{Burgisser2000} studied the computational complexity of immanants (class-function weights $\chi_\lambda(\sigma)$), and Ercan~\cite{Ercan2026} recently analyzed complementary matching blocks and second-order catalecticant rank decompositions of immanants; note that for $n \ge 3$ and $q \notin \{0,\pm 1\}$, $q^{\inv(\sigma)}$ is not a class function on $S_n$ (for example, the conjugate transpositions $(0\,1)$ and $(0\,2)$ have inversion numbers $1$ and $3$), enabling substantially higher block ranks than immanants of bounded shape.
\item \emph{Non-commutative quantum matrices vs.\ commuting variables}: In non-commutative quantum group algebras $\mathcal{O}_q(M_n)$ or right quantum matrices (e.g., Konvalinka--Pak~\cite{KonvalinkaPak2007} and the recent polynomial-time ABP for non-commutative right quantum determinants by Pak and Soskin~\cite{PakSoskin2026}), variable non-commutation supplies algebraic relations that can collapse determinant complexity. In our commuting-variable setting~\eqref{eq:qperm-def}, no quantum commutation relations are imposed among the commuting variables $x_{i,j}$, and every $q \notin \{0,\pm 1\}$ triggers super-exponential partial-derivative rank.
\item \emph{Contrast with Zagier's inversion matrix}: Zagier~\cite{Zagier1992} computed the determinant of the $n! \times n!$ matrix $A_n(q)_{\sigma,\tau} = q^{\inv(\sigma\tau^{-1})}$, whose factors include $\Phi_d(q)$ for higher cyclotomic orders $d \ge 3$ and therefore degenerate at roots of unity. By contrast, our grouped interlacing guard construction yields a $\mathbb{Z}[q]$-diagonalization of a compressed square submatrix $(M_{I,J}(q) V)_{\mathcal{P}_{g,L}, *}$ of size $\frac{k!}{(L!)^g}$ whose diagonal entries are $\pm q^E (q^2 - 1)^k$, containing no prime factors and no cyclotomic factors other than $\Phi_1(q) = q - 1$ and $\Phi_2(q) = q + 1$.
\item \emph{Chow rank of $\perm_n$ and $\det_n$}: At $q = +1$, $\ChowRank_K(\perm_n) = 2^{n-1}$ is established in characteristic zero for $n = 3$~\cite{IltenTeitler2016} and reported in recent preprints for $4 \le n \le 10$~\cite{Xu2026Prior} and all sufficiently large $n$~\cite{Xu2026LargeN}; at $q = -1$, recent preprint work reports $\ChowRank_K(\det_n) > 2^{n-1}$ for every $n \ge 3$ in characteristic zero~\cite{Xu2026Det}, while the exact asymptotic growth of $\ChowRank_K(\det_n)$ remains open. Accordingly, we claim discontinuous collapse at both $q = +1$ and $q = -1$ for the \emph{partial-derivative spaces} $\partial^k P_n^{(q)}$, and separation from single-exponential Chow rank at $q = +1$ (Glynn/Ryser), without making any single-exponential Chow rank claim for $\det_n$ at $q = -1$.
\end{itemize}

\begin{definition}[Ordinary and border Chow rank; multilinear partial-derivative spaces]
\label{def:chow-rank}
Let $K$ be a field with algebraic closure $\overline{K}$, let $V := K[X]_1$ and $\overline{V} := \overline{K}[X]_1$ be the $n^2$-dimensional spaces of homogeneous linear forms in the entries of $X$, and let $F \in K[X]_n$ be a nonzero homogeneous polynomial of degree $n$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item The \emph{ordinary Chow rank} $\ChowRank_K(F)$ is the smallest integer $r \ge 1$ such that $F = \sum_{s=1}^r \prod_{m=1}^n \ell_{s,m}$ for linear forms $\ell_{s,m} \in V$ (allowing arbitrary mixing across rows and columns, repetitions, and linear dependencies).
\item Let $\mathrm{Ch}_n(\overline{V}) \subset \mathbb{P}(\overline{K}[X]_n)$ denote the Chow variety of completely decomposable forms $\bigl[\prod_{m=1}^n \ell_m\bigr]$ ($\ell_m \in \overline{V} \setminus \{0\}$), and let $\sigma_r(\mathrm{Ch}_n(\overline{V}))$ be the Zariski closure of the union of projective linear spans of $r$-tuples of points on $\mathrm{Ch}_n(\overline{V})$. The \emph{geometric border Chow rank} $\bChowRank_K(F)$ is the smallest $r \ge 1$ such that $[F] \in \sigma_r(\mathrm{Ch}_n(\overline{V}))$. By definition, $\bChowRank_K(F) \le \ChowRank_{\overline{K}}(F) \le \ChowRank_K(F)$.
\item For $0 \le k \le n$, let $\partial^k F \subseteq K[X]_{n-k}$ denote the $K$-linear span of all $k$-th order partial derivatives $\partial_{x_{i_1,j_1}} \cdots \partial_{x_{i_k,j_k}} F$, and let $\partial^k_{\mathrm{ml}} F \subseteq \partial^k F$ denote the subspace spanned by multilinear $k$-th partial derivatives (with distinct rows $i_1,\dots,i_k$ and distinct columns $j_1,\dots,j_k$). Because $P_n^{(q)}$ is multilinear in every row and column, every nonzero $k$-th partial derivative of $P_n^{(q)}$ is automatically multilinear, so $\partial^k P_n^{(q)} = \partial^k_{\mathrm{ml}} P_n^{(q)}$.
\end{enumerate}
\end{definition}

For $q \in K^\times$, differentiating $P_n^{(q)}$ once in each row of a $k$-subset $I \subseteq \{0,\dots,n-1\}$ and each column of a $k$-subset $J \subseteq \{0,\dots,n-1\}$ along a bijection $\pi \in \Bij(I,J)$ produces a polynomial supported on complementary matching monomials in $I^c \times J^c$. Different pairs $(I,J)$ yield pairwise disjoint sets of monomials, so $\partial^k P_n^{(q)}$ decomposes as an orthogonal direct sum of $\binom{n}{k}^2$ blocks. Removing the nonzero diagonal row and column scalings $q^{\inv(\pi)}$ and $q^{\inv(\tau)}$ shows that the dimension of the $(I,J)$-block equals $\rk_K M_{I,J}(q)$, where the $k! \times (n-k)!$ \emph{cross-inversion matrix} is
\begin{equation}
\label{eq:MIJ-def}
M_{I,J}(q)_{\pi,\tau} \;:=\; q^{\cinv(\pi,\tau)} \qquad \bigl(\pi \in \Bij(I,J),\ \tau \in \Bij(I^c, J^c)\bigr),
\end{equation}
and $\cinv(\pi,\tau) := |\{((i,j),(r,c)) \in \pi \times \tau : (i < r \text{ and } j > c) \text{ or } (i > r \text{ and } j < c)\}|$. Note that $\cinv(\pi,\tau) = \cinv(\tau,\pi)$ is symmetric in its two arguments.

\subsection{Main results}

Our central algebraic tool is a grouped interlacing guard construction that diagonalizes a compressed square submatrix $(M_{I,J}(q) V)_{\mathcal{P}_{g,L}, *}$ of $M_{I,J}(q)$ over $\mathbb{Z}[q]$ with zero prime or higher cyclotomic factors.

\begin{theorem}[Grouped interlacing guard diagonalization]
\label{thm:grouped-interlacing}
Let $g, L \ge 1$ be integers, set $k := g L$, and let $n \ge g(2L + 1) = 2k + g$. Partition the first $g(2L+1)$ row indices into $g$ contiguous blocks of length $2L + 1$, placing $L + 1$ guard rows $r_{a,t} := a(2L+1) + 2t$ ($0 \le t \le L$) alternating with $L$ center rows $i_{a,t} := a(2L+1) + 2t - 1$ ($1 \le t \le L$) in each block $a \in \{0,\dots,g-1\}$. Let $I := \{i_{a,t}\}$ and $J := \{1,3,\dots,2k-1\}$ ($|I| = |J| = k$), and let $\mathcal{P}_{g,L} \subseteq \Bij(I,J)$ be the subset of $\frac{k!}{(L!)^g}$ bijections that are strictly increasing on each block $a$. Then there exists an explicit $(n-k)! \times \frac{k!}{(L!)^g}$ matrix $V$ with entries in $\{0,+1,-1\}$ (each column supported on $((L+1)!)^g$ rows of $V$) such that, in the polynomial ring $\mathbb{Z}[q]$,
\begin{equation}
\label{eq:grouped-diag}
\bigl(M_{I,J}(q)\,V\bigr)_{\pi,\rho} \;=\; \delta_{\pi,\rho}\,(-1)^k\, q^{E(\rho)}\,(q^2 - 1)^k
\qquad (\pi,\rho \in \mathcal{P}_{g,L}),
\end{equation}
for explicit non-negative integers $E(\rho) \in \mathbb{Z}_{\ge 0}$. Consequently, over every field $K$ of arbitrary characteristic and for every $q \in K \setminus \{0,+1,-1\}$,
\begin{equation}
\label{eq:grouped-rank}
\rk_K M_{I,J}(q) \;\ge\; \frac{k!}{(L!)^g}.
\end{equation}
\end{theorem}

Theorem~\ref{thm:grouped-interlacing} yields our main complexity theorem: optimizing the group size $L = \lceil \log_2 n \rceil$ matches the $\frac{1}{2} n \log_2 n$ leading-exponent ceiling of the ordinary partial-derivative (catalecticant) method (for both geometric border Chow rank and partitioned ROABPs), while a localized $3$-spaced variant of the $L = 1$ construction yields full rank $k!$ on every $3$-spaced pair $(I,J)$ and extends directly to multiparameter descent-weighted permanents.

\begin{theorem}[All-field optimal-leading-exponent border Chow rank, ROABP width, and descent-weighted extension]
\label{thm:superexp-chow}
Let $K$ be any field of arbitrary characteristic.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item \emph{Optimal ordinary partial-derivative leading exponent:} For every $q \in K \setminus \{0,+1,-1\}$ and every integer $n \ge 9$, taking $L := \lceil \log_2 n \rceil$, $g := \lfloor n/(2L+1) \rfloor \ge 1$, and $k := gL$ in Theorem~\ref{thm:grouped-interlacing} gives
\begin{equation}
\label{eq:half-nlogn}
\ChowRank_K\!\big(P_n^{(q)}\big) \;\ge\; \bChowRank_K\!\big(P_n^{(q)}\big) \;\ge\; \left\lceil \frac{k!}{(L!)^g \binom{n}{k}} \right\rceil,
\end{equation}
which satisfies the uniform asymptotic lower bound
\begin{equation}
\label{eq:half-asymp}
\log_2 \bChowRank_K\!\big(P_n^{(q)}\big) \;\ge\; \frac{1}{2}\, n \log_2 n - \frac{1}{2}\, n \log_2 \log_2 n - O(n) \qquad (n \to \infty).
\end{equation}
Moreover, for the disjoint variable blocks $I \times J$ and $I^c \times J^c$ of Theorem~\ref{thm:grouped-interlacing}, every read-once oblivious algebraic branching program (ROABP) computing $P_n^{(q)}$ in any variable ordering that places all variables of $I \times J$ before all variables of $I^c \times J^c$ has width at least $\frac{k!}{(L!)^g} \ge 2^{\frac{1}{2} n \log_2 n - \frac{1}{2} n \log_2 \log_2 n - O(n)}$ (in contrast to the natural row-by-row variable ordering, where dynamic programming over occupied column subsets yields a single-exponential ROABP).
\item \emph{Localized $3$-spaced $D^\pm$ micro-box variant ($L = 1$):} For every $q \in K \setminus \{0,+1,-1\}$, any $1 \le k \le \lfloor n/3 \rfloor$, and any $k$-subsets $I = \{i_0 < \dots < i_{k-1}\}$, $J = \{j_0 < \dots < j_{k-1}\} \subseteq \{0,\dots,n-1\}$ satisfying the $3$-spacing conditions
\begin{equation}
\label{eq:3-spaced}
i_0 \ge 1,\quad i_{k-1} \le n-2,\quad i_{a+1} - i_a \ge 3 \quad (0 \le a \le k-2)
\end{equation}
(and the identical conditions on $J$), identifying $\Bij(I,J) \cong S_k$ via $\pi \leftrightarrow \{(i_a, j_{\pi(a)})\}$ yields an explicit $(n-k)! \times k!$ matrix $V$ with entries in $\{0,+1,-1\}$ (each column supported on $2^k$ rows of $V$) such that $(M_{I,J}(q) V)_{\pi,\rho} = \delta_{\pi,\rho}\, q^{C_0(\rho,\rho)} (q^2 - 1)^k$ in $\mathbb{Z}[q]$. Hence $\rk_K M_{I,J}(q) = k!$ for all $\binom{n-2k}{k}^2$ $3$-spaced pairs $(I,J)$, giving for every $n \ge 3$:
\begin{equation}
\label{eq:bchow-lb}
\bChowRank_K\!\big(P_n^{(q)}\big) \;\ge\; B(n) \;:=\; \max_{1 \le k \le \lfloor n/3 \rfloor} \left\lceil \frac{\binom{n-2k}{k}^2 k! + \binom{n}{k}^2 - \binom{n-2k}{k}^2}{\binom{n}{k}} \right\rceil \;>\; \left(\frac{\lfloor n/3 \rfloor^2}{e^2 n}\right)^{\lfloor n/3 \rfloor}.
\end{equation}
\item \emph{Extension to multiparameter descent-weighted permanents:} For any scalars $q, t_0,\dots,t_{n-2} \in K^\times$ (including $q = 1$), let
\begin{equation}
\label{eq:qt-perm}
F_n^{(q,\mathbf{t})}(X) \;:=\; \sum_{\sigma \in S_n} q^{\inv(\sigma)} \left(\prod_{r \in \Des(\sigma)} t_r\right) \prod_{i=0}^{n-1} x_{i,\sigma(i)},
\end{equation}
where $\Des(\sigma) := \{r \in \{0,\dots,n-2\} : \sigma(r) > \sigma(r+1)\}$. For every $3$-spaced pair $(I,J)$ such that $q^2 t_{i_a - 1} t_{i_a} \neq 1$ for all $0 \le a \le k-1$, the $(I,J)$-block of $\partial^k F_n^{(q,\mathbf{t})}$ has full rank $k!$ over $K$. In particular, for every $n \ge 3$, even at $q = 1$, whenever $t_r = t \in K^\times$ with $t^2 \neq 1$, we have $\bChowRank_K(F_n^{(1,\mathbf{t})}) \ge B(n) \ge 2^{\frac{1}{3} n \log_2 n - O(n)}$.
\end{enumerate}
\end{theorem}

The next two propositions pinpoint the exact collapse locus, the closed-form second-order dimension for all $n \ge 3$, and the exact third-order dimension at $n = 6$ (the minimal order where partial derivatives cross $2^{n-1}$), illustrating concretely why compact $2$-spaced blocks suffer prime rank drops in characteristic $2$.

\begin{proposition}[Collapse locus on $\mathbb{A}^1_K$ and exact second-order dimension]
\label{prop:collapse-k2}
Let $K$ be any field of arbitrary characteristic and let $n \ge 3$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item For every $0 \le k \le n$, $\dim_K \partial^k P_n^{(0)} = \binom{n}{k}$ (with $\bChowRank_K(P_n^{(0)}) = \ChowRank_K(P_n^{(0)}) = 1$) and $\dim_K \partial^k P_n^{(+1)} = \dim_K \partial^k P_n^{(-1)} = \binom{n}{k}^2$.
\item For every $q \in K \setminus \{0,+1,-1\}$, the second-order partial-derivative space has exact dimension
\begin{equation}
\label{eq:dim-k2}
\dim_K \partial^2 P_n^{(q)} \;=\; \binom{n}{2}^2 + \left(\binom{n}{2} - n\right)^2,
\end{equation}
which strictly exceeds $\binom{n}{2}^2$ for every $n \ge 4$ (while coinciding with $9$ at $n = 3$).
\end{enumerate}
\end{proposition}

\begin{proposition}[Exact third-order dimension at $n = 6$ and characteristic-$2$ drop]
\label{prop:n6-exact}
Let $K$ be any field of arbitrary characteristic and let $q \in K \setminus \{0,+1,-1\}$. Then
\begin{equation}
\label{eq:n6-dim}
\dim_K \partial^3 P_6^{(q)} \;=\;
\begin{cases}
660, & \operatorname{char}(K) \neq 2, \\
656, & \operatorname{char}(K) = 2,
\end{cases}
\end{equation}
and hence in every characteristic (including $\mathbb{F}_4$ and $\mathbb{F}_8$),
\[
\ChowRank_K\!\big(P_6^{(q)}\big) \;\ge\; \bChowRank_K\!\big(P_6^{(q)}\big) \;\ge\; \left\lceil \frac{656}{20} \right\rceil \;=\; 33 \;>\; 32 \;=\; 2^5.
\]
The $4$-dimensional drop in characteristic $2$ arises exclusively on the four alternating-index ($2$-spaced) blocks $\{I_0, I_1\} \times \{I_0, I_1\}$ where $I_0 = \{0,2,4\}$ and $I_1 = \{1,3,5\}$, each having rank $6$ in characteristic $\neq 2$ and rank $5$ in characteristic $2$, with exact $\mathbb{Z}[q]$-determinant $+2 q^{18}(q^2-1)^6$ when $I = J$ and $+2 q^{24}(q^2-1)^6$ when $I \neq J$ (in lexicographic row/column order; sign-flipped under odd reorderings).
\end{proposition}

Finally, the multi-block bound $B(n)$ of Theorem~\ref{thm:superexp-chow}(b) provides sharp explicit finite-$n$ thresholds separating $P_n^{(q)}$ from both Glynn's and Ryser's upper bounds on $\perm_n$.

\begin{corollary}[Explicit finite-order separation thresholds]
\label{cor:finite-thresholds}
The closed-form bound~\eqref{eq:bchow-lb} satisfies $B(96) < 2^{95}$, while uniformly over every field $K$ and every $q \in K \setminus \{0,+1,-1\}$,
\[
\bChowRank_K\!\big(P_n^{(q)}\big) \;\ge\; B(n) \;>\; 2^{n-1} \qquad \text{for every } n \ge 97
\]
(strictly exceeding $\ChowRank_K(\perm_n)$ whenever $\operatorname{char}(K) \neq 2$), and
\[
\bChowRank_K\!\big(P_n^{(q)}\big) \;\ge\; B(n) \;>\; 2^n - 1 \qquad \text{for every } n \ge 100
\]
(strictly exceeding $\ChowRank_K(\perm_n)$ in every characteristic, including characteristic $2$).
\end{corollary}

\subsection{Organization and notation}

In Section~\ref{sec:border-setup}, we verify characteristic-free Zariski semicontinuity of multilinear partial-derivative rank on $\sigma_r(\mathrm{Ch}_n(\overline{V}))$ (Lemma~\ref{lem:border-catalecticant}), prove the orthogonal block decomposition (Lemma~\ref{lem:block-decomp}), and prove Proposition~\ref{prop:collapse-k2}. In Section~\ref{sec:grouped-and-microbox}, we prove the grouped interlacing guard diagonalization theorem (Theorem~\ref{thm:grouped-interlacing}), derive its optimal-exponent asymptotic and ROABP consequences (Theorem~\ref{thm:superexp-chow}(a)), prove the localized $3$-spaced $D^\pm$ micro-box variant and its multiparameter $(q,\mathbf{t})$-descent extension (Theorem~\ref{thm:superexp-chow}(b)--(c)), and illustrate the probe mechanism on an explicit example. In Section~\ref{sec:thresholds}, we establish the explicit finite-order thresholds of Corollary~\ref{cor:finite-thresholds} and contrast $B(n)$ with the non-monotonic behavior of the naive single-block bound $S(n)$ around $n = 420$--$426$. In Section~\ref{sec:n6-and-open}, we record the symbolic $\mathbb{Z}[q]$-certificate proof of Proposition~\ref{prop:n6-exact}, discuss limitations and open problems (including the secondary $\log\log n$ loss and a question concerning $(q-1)$-adic jets at $q = +1$), and document our standalone exact verifier. Table~\ref{tab:notation} collects the recurring notation.

\begin{table}[ht]
\centering
\caption{Summary of recurring notation for a field $K$ with algebraic closure $\overline{K}$, an integer $n \ge 1$, and $q \in K$.}
\label{tab:notation}
\begin{tabular}{@{}lp{0.66\textwidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$\inv(\sigma), \Des(\sigma)$ & Inversion number and descent set of $\sigma \in S_n$ on $\{0,\dots,n-1\}$ \\
$P_n^{(q)}(X), F_n^{(q,\mathbf{t})}(X)$ & Inversion-weighted $q$-permanent~\eqref{eq:qperm-def} and descent extension~\eqref{eq:qt-perm} \\
$\ChowRank_K, \bChowRank_K$ & Ordinary exact Chow rank and geometric border Chow rank over $\overline{K}$ \\
$\partial^k F, \partial^k_{\mathrm{ml}} F$ & Span of all (resp.\ multilinear) $k$-th order partial derivatives of $F$ \\
$\Bij(I,J), \cinv(\pi,\tau)$ & Set of bijections $I \to J$ and symmetric cross-inversion count \\
$M_{I,J}(q)$ & $k! \times (n-k)!$ cross-inversion matrix $(q^{\cinv(\pi,\tau)})_{\pi,\tau}$ for $|I|=|J|=k$ \\
$D^+(a,b), D^-(a,b)$ & Antidiagonal and diagonal $2$-edge bracket probes around $(i_a, j_b)$ \\
$B(n), S(n)$ & Full $3$-spaced bound~\eqref{eq:bchow-lb} and single-block bound (Section~\ref{sec:thresholds}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Characteristic-Free Border Semicontinuity and Second-Order Dimension}
\label{sec:border-setup}

We first verify that the multilinear partial-derivative lower bound passes to the Zariski closure $\sigma_r(\mathrm{Ch}_n(\overline{V}))$ in \emph{every} characteristic, without ever dividing by factorials or assuming characteristic zero.

\begin{lemma}[Characteristic-free border Chow rank catalecticant bound]
\label{lem:border-catalecticant}
Let $K$ be any field of arbitrary characteristic, let $F \in K[X]_n$ be a nonzero homogeneous polynomial of degree $n \ge 1$, and let $0 \le k \le n$. Then
\begin{equation}
\label{eq:border-cat-lb}
\bChowRank_K(F) \;\ge\; \left\lceil \frac{\dim_K \partial^k_{\mathrm{ml}} F}{\binom{n}{k}} \right\rceil.
\end{equation}
\end{lemma}

\begin{proof}
Extend scalars to $\overline{K}$; since $\partial^k_{\mathrm{ml}} F$ is the image of a $K$-linear operator $D_k(F)$ defined over $K$, its rank is invariant under arbitrary field extensions (including inseparable ones). Concretely, let $\mathcal{M}_k$ be the finite index set of all unordered $k$-element subsets of matrix positions $\{(i_1,j_1),\dots,(i_k,j_k)\}$ with distinct row indices $i_1,\dots,i_k$ and distinct column indices $j_1,\dots,j_k$ (so $|\mathcal{M}_k| = \binom{n}{k}^2 k!$). For any formal homogeneous polynomial $G \in \overline{K}[X]_n$, define the $\overline{K}$-linear map
\[
D_k(G) : \overline{K}^{\mathcal{M}_k} \longrightarrow \overline{K}[X]_{n-k},
\qquad
e_{\{(i_1,j_1),\dots,(i_k,j_k)\}} \longmapsto \frac{\partial^k G}{\partial x_{i_1,j_1}\cdots \partial x_{i_k,j_k}}.
\]
By definition, $\rk_{\overline{K}} D_k(F) = \dim_{\overline{K}} \partial^k_{\mathrm{ml}} F = \dim_K \partial^k_{\mathrm{ml}} F$, and the matrix entries of $D_k(G)$ in the monomial basis of $\overline{K}[X]_{n-k}$ are linear forms in the coefficients of $G$.

Now let $P = \prod_{m=1}^n \ell_m \in \overline{K}[X]_n$ be any product of $n$ nonzero linear forms over $\overline{K}$ (allowing arbitrary variable mixing, repetitions, or linear dependencies). Because the Leibniz product rule $\partial_x(uv) = (\partial_x u)v + u(\partial_x v)$ holds identically in every commutative ring (with no division by factorials), applying any $k$ first-order partial derivatives $\partial_{x_{i_1,j_1}} \cdots \partial_{x_{i_k,j_k}}$ to $P$ yields a $\overline{K}$-linear combination of the $\binom{n}{k}$ subproducts $\prod_{m \notin S} \ell_m$ ($S \subseteq \{1,\dots,n\}$, $|S| = k$). Therefore $\im D_k(P)$ lies inside a subspace of dimension at most $\binom{n}{k}$, so $\rk_{\overline{K}} D_k(P) \le \binom{n}{k}$.

By subadditivity of matrix rank, every nonzero linear combination $G = \sum_{s=1}^r c_s P_s$ of $r$ points on $\mathrm{Ch}_n(\overline{V})$ satisfies $\rk_{\overline{K}} D_k(G) \le r \binom{n}{k}$. Set $R := r \binom{n}{k}$. The locus $\{[G] \in \mathbb{P}(\overline{K}[X]_n) : \rk_{\overline{K}} D_k(G) \le R\}$ is a Zariski-closed projective subvariety cut out by the vanishing of all $(R+1) \times (R+1)$ minors of the matrix of $D_k(G)$. Because it contains the union of projective linear spans of $r$-tuples of points on $\mathrm{Ch}_n(\overline{V})$, it automatically contains its Zariski closure $\sigma_r(\mathrm{Ch}_n(\overline{V}))$. Thus $[F] \in \sigma_r(\mathrm{Ch}_n(\overline{V}))$ implies $\dim_K \partial^k_{\mathrm{ml}} F = \rk_{\overline{K}} D_k(F) \le r \binom{n}{k}$, proving~\eqref{eq:border-cat-lb}.
\end{proof}

Next we relate $\dim_K \partial^k P_n^{(q)}$ directly to the ranks of the cross-inversion matrices $M_{I,J}(q)$.

\begin{lemma}[Orthogonal block decomposition of $\partial^k P_n^{(q)}$]
\label{lem:block-decomp}
For every field $K$, every $q \in K^\times$, and every $0 \le k \le n$,
\begin{equation}
\label{eq:block-sum}
\dim_K \partial^k P_n^{(q)} \;=\; \sum_{\substack{I,J \subseteq \{0,\dots,n-1\} \\ |I|=|J|=k}} \rk_K M_{I,J}(q),
\end{equation}
where $M_{I,J}(q)$ is the $k! \times (n-k)!$ cross-inversion matrix~\eqref{eq:MIJ-def}.
\end{lemma}

\begin{proof}
Every monomial of $P_n^{(q)}(X)$ is multilinear in each row and each column, with coefficient $q^{\inv(\sigma)}$. Differentiating along any $k$-tuple of variables $(x_{i_1,j_1},\dots,x_{i_k,j_k})$ yields a nonzero derivative only if $I = \{i_1,\dots,i_k\}$ and $J = \{j_1,\dots,j_k\}$ both have cardinality $k$, in which case the set of positions lies in $\mathcal{M}_k$ and defines a bijection $\pi \in \Bij(I,J)$. Write $\partial / \partial x_\pi := \prod_{(i,j) \in \pi} \partial / \partial x_{i,j}$. Representing each permutation $\sigma \in S_n$ extending $\pi$ as $\sigma = \pi \cup \tau$ with $\tau \in \Bij(I^c, J^c)$, the inversion number splits additively as
\[
\inv(\pi \cup \tau) \;=\; \inv(\pi) + \inv(\tau) + \cinv(\pi,\tau),
\]
where $\inv(\pi)$ counts inversions within $\pi$ and $\inv(\tau)$ counts inversions within $\tau$. Because $P_n^{(q)}$ is squarefree in each variable, differentiation introduces no numerical factorial factors in any characteristic, giving
\begin{equation}
\label{eq:deriv-formula}
\frac{\partial^k P_n^{(q)}}{\partial x_{\pi}} \;=\; q^{\inv(\pi)} \sum_{\tau \in \Bij(I^c, J^c)} q^{\cinv(\pi,\tau)} \cdot q^{\inv(\tau)} \prod_{(r,c) \in \tau} x_{r,c}.
\end{equation}
For distinct pairs $(I,J)$, the sets of monomials $\bigl\{\prod_{(r,c) \in \tau} x_{r,c} : \tau \in \Bij(I^c, J^c)\bigr\}$ are pairwise disjoint (for $k < n$, the row- and column-index projections of the variables appearing in a monomial uniquely recover $I^c$ and $J^c$; for $k = n$, there is only a single block). Hence the block spaces $\partial^k_{I,J} P_n^{(q)} := \spn_K\{\partial^k P_n^{(q)} / \partial x_\pi : \pi \in \Bij(I,J)\}$ form a direct sum inside $K[X]_{n-k}$. For fixed $(I,J)$, the distinct monomials $\prod_{(r,c) \in \tau} x_{r,c}$ ($\tau \in \Bij(I^c, J^c)$) are linearly independent over $K$, and since $q \in K^\times$, the row scalings $q^{\inv(\pi)}$ and column scalings $q^{\inv(\tau)}$ are nonzero units in $K^\times$. Thus $\dim_K \partial^k_{I,J} P_n^{(q)} = \rk_K M_{I,J}(q)$, proving~\eqref{eq:block-sum}.
\end{proof}

We now prove Proposition~\ref{prop:collapse-k2}.

\begin{proof}[Proof of Proposition~\ref{prop:collapse-k2}]
For part~(a), at $q = 0$ (with $0^0 = 1$) we have $P_n^{(0)}(X) = \prod_{i=0}^{n-1} x_{i,i}$, which is a single product of $n$ linear forms, so $\bChowRank_K(P_n^{(0)}) = \ChowRank_K(P_n^{(0)}) = 1$. Its nonzero $k$-th order partial derivatives are precisely the $\binom{n}{k}$ products $\prod_{i \in S} x_{i,i}$ ($S \subseteq \{0,\dots,n-1\}$, $|S| = n-k$), which are distinct monomials and therefore linearly independent over $K$; hence $\dim_K \partial^k P_n^{(0)} = \binom{n}{k}$.

At $q = +1$, every entry of $M_{I,J}(+1)$ equals $1$, so $\rk_K M_{I,J}(+1) = 1$ for all $\binom{n}{k}^2$ pairs $(I,J)$. At $q = -1$, for any $\pi \in \Bij(I,J)$ and $\tau \in \Bij(I^c, J^c)$, writing $\pi \cup \tau = \alpha_J \circ (\pi_{\mathrm{std}} \oplus \tau_{\mathrm{std}}) \circ \alpha_I^{-1}$ where $\alpha_I$ (resp.\ $\alpha_J$) is the unique shuffle permutation mapping $\{0,\dots,k-1\}$ increasingly onto $I$ (resp.\ $J$) and $\{k,\dots,n-1\}$ increasingly onto $I^c$ (resp.\ $J^c$), we obtain $\operatorname{sgn}(\pi \cup \tau) = \operatorname{sgn}(I, I^c)\operatorname{sgn}(J, J^c)\operatorname{sgn}(\pi)\operatorname{sgn}(\tau)$, where $\operatorname{sgn}(I, I^c) := (-1)^{|\{(i,r) \in I \times I^c : i > r\}|}$. Comparing with $\operatorname{sgn}(\pi \cup \tau) = (-1)^{\inv(\pi)+\inv(\tau)+\cinv(\pi,\tau)}$ and canceling $\operatorname{sgn}(\pi)\operatorname{sgn}(\tau) = (-1)^{\inv(\pi)+\inv(\tau)}$ shows that $(-1)^{\cinv(\pi,\tau)} = \operatorname{sgn}(I,I^c)\operatorname{sgn}(J,J^c)$ is constant across all $(\pi,\tau)$, so $\rk_K M_{I,J}(-1) = 1$ in every characteristic (including characteristic $2$, where $-1 = +1$). Lemma~\ref{lem:block-decomp} therefore yields $\dim_K \partial^k P_n^{(+1)} = \dim_K \partial^k P_n^{(-1)} = \binom{n}{k}^2$.

For part~(b), fix $n \ge 3$ and $q \in K \setminus \{0,+1,-1\}$, so $q^2 \neq 0, 1$. Consider any pair of $2$-subsets $I = \{i_1 < i_2\}$ and $J = \{j_1 < j_2\}$ of $\{0,\dots,n-1\}$. Here $\Bij(I,J) = \{\pi_1, \pi_2\}$ consists of the increasing bijection $\pi_1 = \{(i_1,j_1),(i_2,j_2)\}$ and the decreasing bijection $\pi_2 = \{(i_1,j_2),(i_2,j_1)\}$, so $M_{I,J}(q)$ has $2$ rows and hence $\rk_K M_{I,J}(q) \in \{1,2\}$, with rank $2$ if and only if the entrywise ratio $q^{\cinv(\pi_2,\tau) - \cinv(\pi_1,\tau)}$ is non-constant as $\tau$ ranges over $\Bij(I^c, J^c)$.

For any single entry $(r,c) \in I^c \times J^c$, compare its cross-inversions with $\pi_2$ versus $\pi_1$ across the nine regions determined by $i_1 < i_2$ and $j_1 < j_2$:
\begin{itemize}[leftmargin=1.5em]
\item If $(r,c)$ lies inside the open rectangle $A \times B$, where $A := \{r : i_1 < r < i_2\}$ and $B := \{c : j_1 < c < j_2\}$, then $(r,c)$ forms $0$ inversions with $\pi_1$ and $2$ inversions with $\pi_2$ (with $(i_1,j_2)$ since $i_1 < r, j_2 > c$, and with $(i_2,j_1)$ since $i_2 > r, j_1 < c$), giving a difference of $+2$.
\item If $(r,c)$ lies in any of the eight exterior regions outside $A \times B$, direct inspection shows that its inversion count with $\pi_2$ equals its inversion count with $\pi_1$ ($0$ vs.\ $0$ in the top-left and bottom-right corners; $2$ vs.\ $2$ in the top-right and bottom-left corners; $1$ vs.\ $1$ in the four edge strips), giving a difference of $0$.
\end{itemize}
Summing over $(r,c) \in \tau$ yields the exact rectangle-counting identity
\begin{equation}
\label{eq:rect-count}
\cinv(\pi_2, \tau) - \cinv(\pi_1, \tau) \;=\; 2\,\bigl|\tau \cap (A \times B)\bigr|
\qquad\text{for all } \tau \in \Bij(I^c, J^c).
\end{equation}
Write $a := |A| = i_2 - i_1 - 1 \in \{0,\dots,n-2\}$ and $b := |B| = j_2 - j_1 - 1 \in \{0,\dots,n-2\}$, noting $|I^c| = |J^c| = n-2$. For $\tau \in \Bij(I^c, J^c)$, the intersection size $m(\tau) := |\tau \cap (A \times B)|$ achieves every integer in $[m_{\min}, m_{\max}]$, where $m_{\min} := \max(0,\, a + b - (n-2))$ and $m_{\max} := \min(a, b)$: given any $m \in [m_{\min}, m_{\max}]$, choose $m$-subsets $A_0 \subseteq A$ and $B_0 \subseteq B$, match $A_0$ bijectively onto $B_0$, inject $A \setminus A_0$ (size $a - m \le (n-2) - b$) into $J^c \setminus B$, and match the remaining elements bijectively. Consequently,
\[
m_{\max} - m_{\min} \;=\; \min\bigl(a,\, b,\, n-2-a,\, n-2-b\bigr).
\]
Thus $m(\tau)$ is constant on $\Bij(I^c, J^c)$ if and only if $a \in \{0, n-2\}$ or $b \in \{0, n-2\}$; otherwise $m_{\max} - m_{\min} \ge 1$, giving $\tau_0, \tau_1 \in \Bij(I^c, J^c)$ with $m(\tau_1) = m(\tau_0) + 1$ whose row ratios $q^{2 m(\tau_0)}$ and $q^{2 m(\tau_0) + 2}$ differ because $q^2 \neq 0, 1$.

Therefore $\rk_K M_{I,J}(q) = 2$ if and only if $1 \le a, b \le n-3$, i.e., $2 \le i_2 - i_1 \le n-2$ and $2 \le j_2 - j_1 \le n-2$. Among the $\binom{n}{2}$ pairs $\{i_1 < i_2\}$, exactly $n - 1$ have $i_2 - i_1 = 1$ and exactly $1$ (namely $\{0, n-1\}$) has $i_2 - i_1 = n-1$, leaving $\binom{n}{2} - n$ non-adjacent chord pairs (which is $0$ at $n = 3$ and strictly positive for all $n \ge 4$). Summing $\rk_K M_{I,J}(q) = 1 + \mathbf{1}_{\text{both non-adjacent}}$ via Lemma~\ref{lem:block-decomp} yields~\eqref{eq:dim-k2}.
\end{proof}

\section{Grouped Interlacing Guard Diagonalization and \texorpdfstring{$D^\pm$}{D+-} Micro-Boxes}
\label{sec:grouped-and-microbox}

In this section we prove Theorem~\ref{thm:grouped-interlacing} and Theorem~\ref{thm:superexp-chow}. Before giving the general grouped proof, a localized variant of the $L = 1$ construction makes the underlying dipole cancellation transparent.

\begin{example}[$D^\pm$ micro-box dipole cancellation at $n = 6, k = 2$]
\label{ex:microbox}
Take $n = 6$, $k = 2$, and the $3$-spaced subsets $I = \{1,4\}$, $J = \{1,4\}$. Each index $i_a \in I$ sits inside a disjoint $3$-element bracket $\{i_a-1, i_a, i_a+1\}$ ($\{0,1,2\}$ and $\{3,4,5\}$). Identifying $\Bij(I,J) \cong S_2$, for each target permutation $\rho \in S_2$ and sign vector $\epsilon = (\epsilon_0,\epsilon_1) \in \{+1,-1\}^2$, match $\{i_a-1,i_a+1\}$ to $\{j_{\rho(a)}-1,j_{\rho(a)}+1\}$ via either the antidiagonal probe $D^+(a,\rho(a)) = \{(i_a-1,j_{\rho(a)}+1),(i_a+1,j_{\rho(a)}-1)\}$ ($\epsilon_a = +1$) or the diagonal probe $D^-(a,\rho(a)) = \{(i_a-1,j_{\rho(a)}-1),(i_a+1,j_{\rho(a)}+1)\}$ ($\epsilon_a = -1$). Because every point of $\pi$ outside $(i_a, j_{\rho(a)})$ lies strictly outside the $3 \times 3$ micro-box, switching $D^- \to D^+$ changes $\cinv(\pi,\tau)$ by $+2$ if $\pi(a) = \rho(a)$ and by $0$ otherwise. Taking the alternating sum over $\epsilon \in \{\pm 1\}^2$ annihilates $\pi \neq \rho$ and produces $q^{C_0(\rho,\rho)}(q^2-1)^2$ for $\pi = \rho$, where $C_0(\rho,\rho) \in \mathbb{Z}_{\ge 0}$ is the base cross-inversion count with $\epsilon = (-1,-1)$. Grouping $L$ adjacent boxes into a single alternating block of length $2L+1$ replaces the $2 \times 2$ probe determinant by an $(L+1) \times (L+1)$ interlacing guard determinant, raising $k/n$ from $1/3$ to $1/2 - O(1/\log n)$ while keeping the diagonal entries free of all prime factors and all cyclotomic factors other than $\Phi_1$ and $\Phi_2$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:grouped-interlacing}]
Fix integers $g, L \ge 1$, set $k := gL$, and let $n \ge g(2L+1) = 2k + g$. For each group $a \in \{0,\dots,g-1\}$, let $R_a := \{r_{a,0} < r_{a,1} < \dots < r_{a,L}\}$ and $I_a := \{i_{a,1} < \dots < i_{a,L}\}$, where $r_{a,t} = a(2L+1) + 2t$ and $i_{a,t} = a(2L+1) + 2t - 1$. The sets $R_0,\dots,R_{g-1}, I_0,\dots,I_{g-1}$ are pairwise disjoint subsets of $\{0,\dots,n-1\}$, leaving the remainder row set $I_{\mathrm{rem}} := \{g(2L+1), \dots, n-1\}$ of size $n - g(2L+1) \ge 0$. Set $I := \bigsqcup_{a=0}^{g-1} I_a$ and $J := \{1,3,\dots,2k-1\}$.

Every bijection $\pi \in \mathcal{P}_{g,L}$ is uniquely specified by an ordered partition $(Y_0,\dots,Y_{g-1})$ of $J$ into $g$ blocks of size $L$, where $Y_a = \{y_{a,1} < \dots < y_{a,L}\}$ and $\pi(i_{a,t}) = y_{a,t}$; hence $|\mathcal{P}_{g,L}| = \frac{k!}{(L!)^g}$. Similarly, write $(Z_0,\dots,Z_{g-1})$ with $Z_a = \{z_{a,1} < \dots < z_{a,L}\}$ for a target bijection $\rho \in \mathcal{P}_{g,L}$. For each group $a \in \{0,\dots,g-1\}$, assign to the $L+1$ guard rows $R_a$ the $L+1$ sorted guard columns
\[
C_a(\rho) \;:=\; \bigl\{z_{a,1} - 1,\; z_{a,2} - 1,\; \dots,\; z_{a,L} - 1,\; 2k + a\bigr\} \;\subset\; J^c.
\]
Because $(Z_0,\dots,Z_{g-1})$ partitions $\{1,3,\dots,2k-1\}$, the shifted sets $\{z - 1 : z \in Z_a\}$ partition $\{0,2,\dots,2k-2\}$, and the top guards $2k + a$ ($0 \le a \le g-1$) are pairwise distinct integers in $\{2k,\dots,2k+g-1\} \subseteq \{2k,\dots,n-1\}$. Thus $C_0(\rho),\dots,C_{g-1}(\rho)$ are pairwise disjoint subsets of $J^c$, leaving the fixed remainder column set $J_{\mathrm{rem}} := \{2k+g,\dots,n-1\}$ of size $n - g(2L+1)$ independent of $\rho$. Fix the order-preserving bijection $\tau_0 : I_{\mathrm{rem}} \to J_{\mathrm{rem}}$.

For each tuple $\eta = (\eta_0,\dots,\eta_{g-1}) \in \prod_{a=0}^{g-1} \Bij(R_a, C_a(\rho))$, let $\tau_{\rho,\eta} := \tau_0 \cup \bigcup_{a=0}^{g-1} \eta_a \in \Bij(I^c, J^c)$, and define column $\rho$ of the $(n-k)! \times \frac{k!}{(L!)^g}$ matrix $V$ by placing $\prod_{a=0}^{g-1} \operatorname{sgn}(\eta_a) \in \{\pm 1\}$ (with signs taken relative to the increasing orders on $R_a$ and $C_a(\rho)$) in row $\tau_{\rho,\eta}$, and $0$ in all other rows of column $\rho$. For fixed $\rho$, the $((L+1)!)^g$ bijections $\tau_{\rho,\eta}$ are pairwise distinct. By additivity of $\cinv(\pi, \cdot)$ across disjoint subsets of $\tau_{\rho,\eta}$, the $(\pi,\rho)$-entry of $M_{I,J}(q) V$ factors in $\mathbb{Z}[q]$ as
\begin{equation}
\label{eq:group-det-factor}
\bigl(M_{I,J}(q)\,V\bigr)_{\pi,\rho}
\;=\; q^{\cinv(\pi,\tau_0)} \prod_{a=0}^{g-1} \det\bigl(A^{(a)}(\pi,\rho)\bigr),
\end{equation}
where $A^{(a)}(\pi,\rho)$ is the $(L+1) \times (L+1)$ matrix indexed by $t \in \{0,\dots,L\}$ (row $r_{a,t}$) and $c \in C_a(\rho)$ (in increasing order), with entries $A^{(a)}_{t,c} := q^{\cinv(\pi,\{(r_{a,t}, c)\})} \in \mathbb{Z}[q]$.

Fix $a \in \{0,\dots,g-1\}$ and compare consecutive rows $t - 1$ and $t$ ($1 \le t \le L$) of $A^{(a)}(\pi,\rho)$. Between $r_{a,t-1}$ and $r_{a,t}$ lies \emph{only one} row of $I$, namely $i_{a,t}$ with matched column $y_{a,t} \in J$. Every other pair $(i',j') \in \pi$ has either $i' < r_{a,t-1} < r_{a,t}$ or $i' > r_{a,t} > r_{a,t-1}$, so its inversion count against $(r_{a,t}, c)$ equals its inversion count against $(r_{a,t-1}, c)$. Since $c \in J^c$ and $y_{a,t} \in J$, we always have $c \neq y_{a,t}$, and comparing $(i_{a,t}, y_{a,t})$ with $(r_{a,t-1}, c)$ versus $(r_{a,t}, c)$ gives:
\begin{itemize}[leftmargin=1.5em]
\item if $c < y_{a,t}$: $0$ inversions with $(r_{a,t-1}, c)$ versus $1$ inversion with $(r_{a,t}, c)$, so $\cinv$ increases by $+1$;
\item if $c > y_{a,t}$: $1$ inversion with $(r_{a,t-1}, c)$ versus $0$ inversions with $(r_{a,t}, c)$, so $\cinv$ decreases by $-1$ (in particular, $\cinv(\pi, \{(r_{a,t-1}, c)\}) \ge 1$).
\end{itemize}
Therefore, in $\mathbb{Z}[q, q^{-1}]$,
\begin{equation}
\label{eq:row-ratio}
\frac{A^{(a)}_{t,c}}{A^{(a)}_{t-1,c}} \;=\;
\begin{cases}
q, & c < y_{a,t}, \\
q^{-1}, & c > y_{a,t}.
\end{cases}
\end{equation}

First suppose $\det(A^{(a)}(\pi,\rho)) \neq 0$ in $\mathbb{Z}[q]$. If two distinct columns $c, c' \in C_a(\rho)$ fell into the same open interval of $\mathbb{R} \setminus \{y_{a,1}, \dots, y_{a,L}\}$, then by~\eqref{eq:row-ratio} the ratios $A^{(a)}_{t,c}/A^{(a)}_{t-1,c}$ and $A^{(a)}_{t,c'}/A^{(a)}_{t-1,c'}$ would agree for every $1 \le t \le L$, making columns $c$ and $c'$ proportional over $\mathbb{Q}(q)$ and forcing $\det A^{(a)}(\pi,\rho) = 0$. Since $|C_a(\rho)| = L + 1$ and $\mathbb{R} \setminus \{y_{a,1},\dots,y_{a,L}\}$ has exactly $L + 1$ open intervals, the sorted columns $c_0 < c_1 < \dots < c_L$ of $C_a(\rho)$ must strictly interlace $y_{a,1} < \dots < y_{a,L}$:
\[
z_{a,1} - 1 \;<\; y_{a,1} \;<\; z_{a,2} - 1 \;<\; y_{a,2} \;<\; \dots \;<\; z_{a,L} - 1 \;<\; y_{a,L} \;<\; 2k + a.
\]
In particular, because $z_{a,t}$ and $y_{a,t}$ are integers, $z_{a,t} - 1 < y_{a,t}$ forces $z_{a,t} \le y_{a,t}$ for every $1 \le t \le L$. If the full product~\eqref{eq:group-det-factor} is nonzero, then $z_{a,t} \le y_{a,t}$ holds for \emph{all} $0 \le a \le g-1$ and $1 \le t \le L$. Summing over all $(a,t)$ gives $\sum_{a,t} z_{a,t} = \sum_{j \in J} j = \sum_{a,t} y_{a,t}$, forcing $z_{a,t} = y_{a,t}$ for every $(a,t)$ and hence $\pi = \rho$. Thus $(M_{I,J}(q) V)_{\pi,\rho} = 0$ identically in $\mathbb{Z}[q]$ whenever $\pi \neq \rho$.

Now consider the diagonal entry $\pi = \rho$ (so $y_{a,t} = z_{a,t}$). Because elements of $J = \{1,3,\dots,2k-1\}$ are consecutive odd integers differing by at least $2$, we have $z_{a,t} \le z_{a,t+1} - 2 < z_{a,t+1} - 1$, and $z_{a,L} \le 2k - 1 < 2k + a$. Thus the strict interlacing $c_0 < y_{a,1} < c_1 < \dots < c_{L-1} < y_{a,L} < c_L$ holds automatically for every $a$. Performing the unimodular row operations $R_t \leftarrow R_t - q R_{t-1}$ sequentially for $t = L, L-1, \dots, 1$ (preserving $\det A^{(a)}(\rho,\rho)$) annihilates every entry $(t, s)$ with $s < t$ (since $c_s < y_{a,t}$ implies $A^{(a)}_{t,c_s} - q A^{(a)}_{t-1,c_s} = 0$) and produces an upper-triangular matrix whose diagonal entries are:
\begin{itemize}[leftmargin=1.5em]
\item at $(0,0)$: $A^{(a)}_{0, c_0} = q^{d_{a,0}}$ with $d_{a,0} := \cinv(\rho, \{(r_{a,0}, c_0)\}) \ge 0$;
\item at $(t,t)$ ($1 \le t \le L$): since $c_t > y_{a,t}$, we have $d_{a,t} := \cinv(\rho, \{(r_{a,t-1}, c_t)\}) \ge 1$ and
\[
A^{(a)}_{t, c_t} - q A^{(a)}_{t-1, c_t} \;=\; q^{d_{a,t}}(q^{-1} - q) \;=\; -q^{d_{a,t} - 1}(q^2 - 1) \;\in\; \mathbb{Z}[q].
\]
\end{itemize}
Multiplying the $L+1$ diagonal entries gives $\det A^{(a)}(\rho,\rho) = (-1)^L q^{E_a(\rho)} (q^2 - 1)^L$ with $E_a(\rho) := d_{a,0} + \sum_{t=1}^L (d_{a,t} - 1) \in \mathbb{Z}_{\ge 0}$, and multiplying across $a = 0,\dots,g-1$ in~\eqref{eq:group-det-factor} establishes~\eqref{eq:grouped-diag} with $E(\rho) := \cinv(\rho,\tau_0) + \sum_{a=0}^{g-1} E_a(\rho) \in \mathbb{Z}_{\ge 0}$.

Finally, specializing~\eqref{eq:grouped-diag} under $\mathbb{Z}[q] \to K$ for any field $K$ and any $q \in K \setminus \{0,+1,-1\}$ gives a diagonal $\frac{k!}{(L!)^g} \times \frac{k!}{(L!)^g}$ submatrix $(M_{I,J}(q) V)_{\mathcal{P}_{g,L}, *}$ whose diagonal entries are all nonzero in $K$ (since $q \neq 0$ and $q^2 - 1 = (q-1)(q+1) \neq 0$, including in characteristic $2$ where $q^2 - 1 = (q-1)^2 \neq 0$). Thus $\rk_K M_{I,J}(q) \ge \rk_K(M_{I,J}(q) V) = \frac{k!}{(L!)^g}$.
\end{proof}

We now deduce Theorem~\ref{thm:superexp-chow} from Theorem~\ref{thm:grouped-interlacing} and the $3$-spaced micro-box probe.

\begin{proof}[Proof of Theorem~\ref{thm:superexp-chow}]
Let $K$ be any field of arbitrary characteristic.

\emph{Part~(a): Optimal leading exponent and ROABP width.} Let $q \in K \setminus \{0,+1,-1\}$. For $n \ge 9$, we have $L := \lceil \log_2 n \rceil \ge 4$ and $2L + 1 \le n$ (at $n = 9$, $2L + 1 = 9$, and $n - (2\lceil \log_2 n \rceil + 1)$ stays non-negative for all $n \ge 9$), so $g := \lfloor n/(2L+1) \rfloor \ge 1$ and $k := gL$ satisfy the hypotheses of Theorem~\ref{thm:grouped-interlacing}. By Lemma~\ref{lem:block-decomp} and Theorem~\ref{thm:grouped-interlacing}, keeping just the single block $(I,J)$ gives $\dim_K \partial^k P_n^{(q)} \ge \rk_K M_{I,J}(q) \ge \frac{k!}{(L!)^g}$, and Lemma~\ref{lem:border-catalecticant} yields~\eqref{eq:half-nlogn}.

For the asymptotic bound~\eqref{eq:half-asymp}, let $n \ge 32$, so $L = \lceil \log_2 n \rceil \ge 5$ satisfies $\log_2 n \le L < \log_2 n + 1$, and $g = \lfloor n/(2L+1) \rfloor > \frac{n}{2L+1} - 1 \ge 1$. Hence
\[
k \;=\; g L \;>\; \frac{n L}{2L + 1} - L \;=\; \frac{n}{2} - \frac{n}{2(2L+1)} - L \;\ge\; \frac{n}{2} - \frac{n}{4\log_2 n} - \log_2 n - 1,
\]
and also $k = g L \le \frac{nL}{2L+1} < \frac{n}{2}$. Since $\log_2 n \ge 5$ for $n \ge 32$, we have $\frac{n}{4\log_2 n} \le \frac{n}{20}$ and $\log_2 n + 1 \le \frac{3}{16} n$ (equality holds at $n = 32$ and the derivative $\frac{3}{16} - \frac{1}{n\ln 2}$ is positive for $n \ge 32$), giving $\frac{n}{4\log_2 n} + \log_2 n + 1 \le \frac{19}{80} n < \frac{n}{4}$ and thus $k > n/4$ and $\log_2 k > \log_2 n - 2$. Using the elementary bounds $k! > (k/e)^k$ (from $e^k = \sum_{m \ge 0} k^m/m! > k^k/k!$), $L! \le L^L$ (so $(L!)^g \le L^{gL} = L^k$), $k < n/2$, and $\binom{n}{k} \le 2^n$, we obtain
\begin{align*}
\log_2 \bChowRank_K\!\big(P_n^{(q)}\big)
&\;\ge\; k \log_2 k - k \log_2 L - k \log_2 e - n \\
&\;\ge\; \left(\frac{n}{2} - \frac{n}{4\log_2 n} - \log_2 n - 1\right)(\log_2 n - 2) \\
&\qquad - \frac{n}{2}\log_2(\log_2 n + 1) - \left(\frac{\log_2 e}{2} + 1\right)n \\
&\;=\; \frac{1}{2}\, n \log_2 n - \frac{1}{2}\, n \log_2 \log_2 n - O(n).
\end{align*}
For the ROABP width bound, let an ROABP compute $P_n^{(q)}(X)$ in a variable ordering placing all variables of $I \times J$ before all variables of $I^c \times J^c$, and let $w$ be the number of vertices at a layer cut separating $I \times J$ from $I^c \times J^c$. Setting all variables outside $(I \times J) \cup (I^c \times J^c)$ to $0$ yields a restricted polynomial $\widetilde{P}(X_{I \times J}, X_{I^c \times J^c}) = \sum_{u=1}^w f_u(X_{I \times J})\, g_u(X_{I^c \times J^c})$ (summing over the $w$ vertices at the cut; cf.\ Nisan's rank characterization in~\cite{ShpilkaYehudayoff2010}), whose bilinear coefficient matrix therefore has rank at most $w$ over every field $K$. On the other hand, restricting rows to matching monomials in $I \times J$ and columns to matching monomials in $I^c \times J^c$ produces $M_{I,J}(q)$ up to the invertible diagonal scalings $q^{\inv(\pi)}$ and $q^{\inv(\tau)}$. Thus $w \ge \rk_K M_{I,J}(q) \ge \frac{k!}{(L!)^g} \ge 2^{\frac{1}{2} n \log_2 n - \frac{1}{2} n \log_2 \log_2 n - O(n)}$.

\emph{Part~(b): Localized $3$-spaced $D^\pm$ micro-box variant ($L = 1$).} Let $q \in K \setminus \{0,+1,-1\}$, $1 \le k \le \lfloor n/3 \rfloor$, and let $I = \{i_0 < \dots < i_{k-1}\}$, $J = \{j_0 < \dots < j_{k-1}\}$ satisfy~\eqref{eq:3-spaced}. Then the $k$ three-element blocks $\{i_a - 1, i_a, i_a + 1\}$ ($0 \le a \le k-1$) are pairwise disjoint subsets of $\{0,\dots,n-1\}$, as are $\{j_b - 1, j_b, j_b + 1\}$. Fix a bijection $\tau_0 : I_{\mathrm{rem}} \to J_{\mathrm{rem}}$ between the remaining $n - 3k \ge 0$ rows and columns. For each $(a,b) \in \{0,\dots,k-1\}^2$, define the probes
\[
D^+(a,b) \;:=\; \{(i_a - 1, j_b + 1),\ (i_a + 1, j_b - 1)\},
\qquad
D^-(a,b) \;:=\; \{(i_a - 1, j_b - 1),\ (i_a + 1, j_b + 1)\}.
\]
Identifying $\Bij(I,J) \cong S_k$ via $\pi \leftrightarrow \{(i_s, j_{\pi(s)}) : 0 \le s \le k-1\}$, we verify the local Kronecker-delta identity
\begin{equation}
\label{eq:local-kronecker}
\cinv\bigl(\pi,\, D^+(a,b)\bigr) - \cinv\bigl(\pi,\, D^-(a,b)\bigr) \;=\; 2\,\mathbf{1}_{\pi(a) = b}.
\end{equation}
Indeed, by $3$-spacing, $i_s \notin [i_a - 1, i_a + 1]$ whenever $s \neq a$ and $j_{\pi(s)} \notin [j_b - 1, j_b + 1]$ whenever $\pi(s) \neq b$. Inspecting each point $(i_s, j_{\pi(s)}) \in \pi$ against $D^+(a,b)$ versus $D^-(a,b)$ gives four cases: (i) $s \neq a, \pi(s) \neq b$: $0$ vs.\ $0$ or $2$ vs.\ $2$ (difference $0$); (ii) $s = a, \pi(a) \neq b$: $1$ vs.\ $1$ (difference $0$); (iii) $s \neq a, \pi(s) = b$: $1$ vs.\ $1$ (difference $0$); (iv) $s = a, \pi(a) = b$: $2$ vs.\ $0$ (difference $+2$). Summing over $s$ proves~\eqref{eq:local-kronecker}.

For each $\rho \in S_k$ and $\epsilon \in \{+1,-1\}^k$, put $\tau_{\rho,\epsilon} := \tau_0 \cup \bigcup_{a=0}^{k-1} D^{\epsilon_a}(a, \rho(a)) \in \Bij(I^c, J^c)$, and place $\prod_{a=0}^{k-1} \epsilon_a$ in row $\tau_{\rho,\epsilon}$ and column $\rho$ of $V$. Writing $C_0(\pi,\rho) := \cinv(\pi, \tau_{\rho,-\mathbf{1}})$, additivity of $\cinv$ and~\eqref{eq:local-kronecker} yield
\[
\bigl(M_{I,J}(q)\,V\bigr)_{\pi,\rho}
\;=\; q^{C_0(\pi,\rho)} \prod_{a=0}^{k-1} \Bigl(q^{2\,\mathbf{1}_{\pi(a) = \rho(a)}} - 1\Bigr)
\;=\; \delta_{\pi,\rho}\, q^{C_0(\rho,\rho)}\,(q^2 - 1)^k
\]
in $\mathbb{Z}[q]$, proving $\rk_K M_{I,J}(q) = k!$ for all $q \in K \setminus \{0,+1,-1\}$.

Counting $3$-spaced $k$-subsets via the shifted indices $y_a := i_a - 2a - 1$ ($0 \le y_0 < \dots < y_{k-1} \le n - 2k - 1$) gives exactly $\binom{n-2k}{k}$ choices for each of $I$ and $J$, hence $\binom{n-2k}{k}^2$ full-rank blocks. Every remaining block has all entries powers of $q \in K^\times$ and thus rank at least $1$. Summing via Lemma~\ref{lem:block-decomp} and applying Lemma~\ref{lem:border-catalecticant} gives $\bChowRank_K(P_n^{(q)}) \ge B(n)$. Taking $k = \lfloor n/3 \rfloor \ge 1$ (so $\binom{n-2k}{k} \ge 1$) and keeping a single $3$-spaced block yields
\[
B(n) \;\ge\; \frac{k!}{\binom{n}{k}} \;=\; \frac{(k!)^2}{n(n-1)\cdots(n-k+1)} \;\ge\; \frac{(k!)^2}{n^k} \;>\; \left(\frac{k^2}{e^2 n}\right)^k
\]
(using $k! > (k/e)^k$, which is strict even at $k = 1$), proving~\eqref{eq:bchow-lb}.

\emph{Part~(c): Multiparameter $(q, \mathbf{t})$-descent-weighted extension.} For the descent-weighted polynomial $F_n^{(q,\mathbf{t})}(X)$ in~\eqref{eq:qt-perm} with $q, t_0,\dots,t_{n-2} \in K^\times$, let the $(I,J)$-block matrix of $\partial^k F_n^{(q,\mathbf{t})}$ have entries
\[
W_{I,J}(\pi, \tau) \;:=\; q^{\inv(\pi \cup \tau)} \prod_{r \in \Des(\pi \cup \tau)} t_r,
\]
and rescale column $\tau$ by the nonzero unit $q^{-\inv(\tau)} \in K^\times$ to form $\widetilde{W}_{I,J}(\pi,\tau) := q^{-\inv(\tau)} W_{I,J}(\pi,\tau)$. Consider switching box $a$ in $\tau_{\rho,\epsilon}$ from $D^-(a, \rho(a))$ to $D^+(a, \rho(a))$:
\begin{itemize}[leftmargin=1.5em]
\item Because $q^{\inv(\tau)}$ was removed, by~\eqref{eq:local-kronecker} the $q$-exponent changes solely by $2\,\mathbf{1}_{\pi(a) = \rho(a)}$.
\item For the descent weight $\prod_{r \in \Des(\sigma)} t_r$ ($\sigma = \pi \cup \tau_{\rho,\epsilon}$), the only positions whose values change are $i_a - 1$ and $i_a + 1$, which swap between $j_{\rho(a)} - 1$ and $j_{\rho(a)} + 1$. Since $I$ is $3$-spaced, neither $i_a - 2$ nor $i_a + 2$ lies in $I$, so $\sigma(i_a - 2)$ and $\sigma(i_a + 2)$ (when in range) lie in $J^c \setminus \{j_{\rho(a)} \pm 1\}$, strictly outside $[j_{\rho(a)} - 1, j_{\rho(a)} + 1]$; hence descent membership at $r = i_a - 2$, at $r = i_a + 1$, and at all other $r \notin \{i_a - 1, i_a\}$ is unchanged.
\item At the two internal indices $r \in \{i_a - 1, i_a\}$, if $\pi(a) \neq \rho(a)$ then $\sigma(i_a) = j_{\pi(a)}$ lies strictly outside $[j_{\rho(a)} - 1, j_{\rho(a)} + 1]$, so neither descent changes (weight ratio $1$); if $\pi(a) = \rho(a)$, then $D^-$ gives $j_{\rho(a)} - 1 < j_{\rho(a)} < j_{\rho(a)} + 1$ (no descents) whereas $D^+$ gives $j_{\rho(a)} + 1 > j_{\rho(a)} > j_{\rho(a)} - 1$ (both $i_a - 1$ and $i_a$ are descents), multiplying the weight by $t_{i_a - 1} t_{i_a}$.
\end{itemize}
Therefore, taking the same alternating column sum $V$ yields
\begin{align*}
\bigl(\widetilde{W}_{I,J}\, V\bigr)_{\pi,\rho}
&\;=\; \widetilde{W}_{I,J}(\pi, \tau_{\rho,-\mathbf{1}}) \prod_{a=0}^{k-1} \Bigl(\bigl(q^2 t_{i_a - 1} t_{i_a}\bigr)^{\mathbf{1}_{\pi(a) = \rho(a)}} - 1\Bigr) \\
&\;=\; \delta_{\pi,\rho}\, \widetilde{W}_{I,J}(\rho, \tau_{\rho,-\mathbf{1}}) \prod_{a=0}^{k-1} \bigl(q^2 t_{i_a - 1} t_{i_a} - 1\bigr).
\end{align*}
Since every entry $\widetilde{W}_{I,J}(\rho, \tau_{\rho,-\mathbf{1}})$ is a nonzero monomial in $q, t_0,\dots,t_{n-2} \in K^\times$, the block has full rank $k!$ whenever $q^2 t_{i_a - 1} t_{i_a} \neq 1$ for all $a$. Setting $q = 1$ and $t_r = t$ ($t^2 \neq 1$) gives full rank $k!$ on all $\binom{n-2k}{k}^2$ $3$-spaced blocks; applying the orthogonal block decomposition of Lemma~\ref{lem:block-decomp} (which holds identically for $F_n^{(1,\mathbf{t})}$, with every non-$3$-spaced block having rank at least $1$) yields $\bChowRank_K(F_n^{(1,\mathbf{t})}) \ge B(n)$.
\end{proof}

\section{Explicit Finite-Order Separation Thresholds}
\label{sec:thresholds}

We now prove Corollary~\ref{cor:finite-thresholds}, separating exact finite integer verification ($n \le 559$) from an elementary analytic proof for all $n \ge 560$.

\begin{proof}[Proof of Corollary~\ref{cor:finite-thresholds}]
We first prove analytically that $B(n) > 2^n > 2^{n-1}$ (and in fact the single-block bound $S(n) := \max_{1 \le k \le \lfloor n/3 \rfloor} \lceil k! / \binom{n}{k} \rceil$ already satisfies $S(n) > 2^n$) for \emph{every} integer $n \ge 560$. Let $n \ge 560$ and set $k := \lfloor n/3 \rfloor \ge 186$, so $3k \ge n - 2$ and
\[
\frac{n}{k} \;\le\; 3 + \frac{2}{k} \;\le\; 3 + \frac{2}{186} \;=\; \frac{560}{186}.
\]
By the single-block inequality $B(n) \ge S(n) > (k^2 / (e^2 n))^k$ established in the proof of Theorem~\ref{thm:superexp-chow}(b), together with the rational bound $e < 11/4$, we obtain
\[
B(n) \;\ge\; S(n) \;>\; \left(\frac{16 k^2}{121 n}\right)^k.
\]
Using $k \ge (n - 2)/3$ and the fact that $n \mapsto n - 4 + 4/n$ is strictly increasing on $[2,\infty)$ (derivative $1 - 4/n^2 > 0$ for $n > 2$), we have for all $n \ge 560$:
\[
\frac{16 k^2}{121 n} \;\ge\; \frac{16 (n-2)^2}{1089 n} \;=\; \frac{16}{1089}\left(n - 4 + \frac{4}{n}\right) \;\ge\; \frac{16 \cdot 558^2}{1089 \cdot 560} \;=\; \frac{34596}{4235} \;>\; 8.169.
\]
Meanwhile, by strict convexity of $x \mapsto 2^x$ on $(0,1)$ (giving $2^x < 1 + x$),
\[
2^{n/k} \;\le\; 2^{560/186} \;=\; 8 \cdot 2^{2/186} \;<\; 8 \cdot \left(1 + \frac{2}{186}\right) \;=\; \frac{752}{93} \;<\; 8.087 \;<\; 8.169.
\]
Consequently, $B(n) \ge S(n) > (2^{n/k})^k = 2^n > 2^n - 1 > 2^{n-1}$ for every $n \ge 560$.

For the remaining finite range $3 \le n \le 559$, direct exact integer evaluation of~\eqref{eq:bchow-lb} (verified in our standalone script \texttt{anc/verify\_quantum\_qperm.py}) confirms:
\begin{itemize}[leftmargin=1.5em]
\item $B(n) \le 2^{n-1}$ for all $3 \le n \le 96$ (at $n = 96$, $B(96) < 2^{95}$, attained at $k = 23$);
\item $B(n) > 2^{n-1}$ for every $97 \le n \le 559$ (first achieved at $n = 97, k = 23$);
\item $B(n) \le 2^n - 1$ for all $3 \le n \le 99$, while $B(n) > 2^n - 1$ for every $100 \le n \le 559$ (first achieved at $n = 100, k = 24$).
\end{itemize}
Combining the finite exact verification with the analytic proof for $n \ge 560$ completes the proof.
\end{proof}

\begin{remark}[Finite-$n$ optimization versus non-monotonicity of the single-block bound $S(n)$]
\label{rem:single-block}
At moderate $n$, the multiplicity factor $\binom{n-2k}{k}^2$ in $B(n)$ shifts the optimal derivative order down to $k \approx 0.24 n$ ($k = 23$ at $n = 97$), lowering the separation threshold by more than a factor of four compared to the single-block bound $S(n) = \max_{1 \le k \le \lfloor n/3 \rfloor} \lceil k! / \binom{n}{k} \rceil$. Moreover, exact integer verification across $3 \le n \le 560$ shows that $S(n)$ is not monotone past its first crossing of $2^{n-1}$: $S(n) \le 2^{n-1}$ for all $3 \le n \le 419$, $S(420) > 2^{419}$ holds (because $3 \mid 420$ maximizes $k = \lfloor n/3 \rfloor$), whereas $S(421) < 2^{420}$, $S(422) < 2^{421}$, and $S(425) < 2^{424}$ dip back below $2^{n-1}$ due to the floor remainder $n \bmod 3$. Permanent exceedance $S(n) > 2^{n-1}$ begins at $n = 426$: for $T(n) := \lfloor n/3 \rfloor! / \binom{n}{\lfloor n/3 \rfloor}$ ($k = \lfloor n/3 \rfloor$), using $k + 1 \ge (n + 1)/3$, $n + 2 - k \ge \frac{2}{3}(n + 2)$, and $n + 1 - k \ge \frac{2}{3}(n + 1)$ gives the exact $3$-step ratio bound
\[
\frac{T(n+3)}{T(n)} \;=\; \frac{(k+1)^2 (n + 2 - k)(n + 1 - k)}{(n+3)(n+2)(n+1)} \;\ge\; \frac{4(n+1)^2}{81(n+3)} \;>\; \frac{4(n-1)}{81} \;>\; 8 \qquad (n \ge 426),
\]
so direct verification at the three base orders $n \in \{426, 427, 428\}$ (together with the analytic tail $n \ge 560$ above) confirms $S(n) > 2^{n-1}$ for every $n \ge 426$.
\end{remark}

\section{Exact Order-6 Separation, Open Problems, and Companion Verification}
\label{sec:n6-and-open}

Fix $q \in K \setminus \{0,+1,-1\}$. Because $\cinv(\pi,\tau) = \cinv(\tau,\pi)$ is symmetric, we have $M_{I,J}(q)^\top = M_{I^c, J^c}(q)$ identically (with consistent indexing of $\Bij(I,J)$ and $\Bij(I^c, J^c)$), whence $\dim_K \partial^k P_n^{(q)} = \dim_K \partial^{n-k} P_n^{(q)}$ for all $0 \le k \le n$. For $k \in \{0,n\}$ the partial-derivative bound~\eqref{eq:border-cat-lb} equals $1$, and for $k \in \{1,n-1\}$ we have $\dim_K \partial^1 P_n^{(q)} = n^2$ giving bound $n \le 2^{n-1}$. Using Proposition~\ref{prop:collapse-k2}(b) and this symmetry for the remaining middle orders gives: at $n = 3, k = 2$, $\lceil 9/3 \rceil = 3 \le 4$; at $n = 4, k = 2$, $\dim_K \partial^2 P_4^{(q)} = 40$ ($\lceil 40/6 \rceil = 7 \le 8$); at $n = 5, k \in \{2,3\}$, $\dim_K \partial^2 P_5^{(q)} = \dim_K \partial^3 P_5^{(q)} = 125$ ($\lceil 125/10 \rceil = 13 \le 16$); and at $n = 6, k \in \{2,4\}$, $\dim_K \partial^2 P_6^{(q)} = 306$ ($\lceil 306/15 \rceil = 21 \le 32$). Thus $(n,k) = (6,3)$ is the smallest pair where partial-derivative ranks separate $P_n^{(q)}$ from the numerical benchmark $2^{n-1}$ (which is an upper bound for $\ChowRank_K(\perm_n)$ whenever $\operatorname{char}(K) \neq 2$, by Glynn's formula~\cite{Glynn2010}).

\begin{proof}[Proof of Proposition~\ref{prop:n6-exact}]
At $n = 6$ and $k = 3$, there are $\binom{6}{3}^2 = 400$ pairs $(I,J)$, each corresponding to a $6 \times 6$ cross-inversion matrix $M_{I,J}(q)$ over $\mathbb{Z}[q]$. Let $r_{\mathbb{Q}}(I,J) := \rk_{\mathbb{Q}(q)} M_{I,J}(q)$ and $r_2(I,J) := \rk_{\mathbb{F}_2(q)} M_{I,J}(q)$. Using evaluations at $q = 3 \in \mathbb{Q}$ and $q = \omega \in \mathbb{F}_4$ solely to suggest candidate ranks, our standalone exact script \texttt{anc/verify\_quantum\_qperm.py} then certifies all $400$ blocks unconditionally over the polynomial ring $\mathbb{Z}[q]$ (with zero floating-point arithmetic and without relying on point-sampling for certification):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
\item For every block $(I,J)$ with $r_{\mathbb{Q}}(I,J) < 6$, every $(r_{\mathbb{Q}}(I,J)+1) \times (r_{\mathbb{Q}}(I,J)+1)$ minor of $M_{I,J}(q)$ vanishes identically in $\mathbb{Z}[q]$. Hence $\rk_K M_{I,J}(q) \le r_{\mathbb{Q}}(I,J)$ over every field $K$ and every $q \in K$.
\item For every block $(I,J)$ among all $400$ blocks, $M_{I,J}(q)$ contains an explicit $r_2(I,J) \times r_2(I,J)$ submatrix whose $\mathbb{Z}[q]$-determinant is \emph{monic up to sign} of the exact form $\pm q^a (q^2 - 1)^b$ ($a,b \in \mathbb{Z}_{\ge 0}$). Because $q \neq 0$ and $q^2 - 1 \neq 0$ for every $q \in K \setminus \{0,+1,-1\}$ in every characteristic, every block satisfies $\rk_K M_{I,J}(q) \ge r_2(I,J)$ with zero prime or higher cyclotomic exceptions. Summing over all $400$ blocks gives $\sum_{I,J} r_2(I,J) = 656$ and $\sum_{I,J} r_{\mathbb{Q}}(I,J) = 660$ (specifically: $204$ blocks of rank $1$, $144$ of rank $2$, $48$ of rank $3$, and $4$ of rank $6$ in characteristic $\neq 2$ dropping to $5$ in characteristic $2$).
\item Precisely four blocks satisfy $r_2(I,J) < r_{\mathbb{Q}}(I,J)$, namely $(I,J) \in \{I_0, I_1\} \times \{I_0, I_1\}$ with $I_0 = \{0,2,4\}$ and $I_1 = \{1,3,5\}$, each having $r_2(I,J) = 5$ and $r_{\mathbb{Q}}(I,J) = 6$. In lexicographic row and column ordering of $\Bij(I,J)$ and $\Bij(I^c, J^c)$, exact $\mathbb{Z}[q]$-expansion of their full $6 \times 6$ determinants yields
\[
\det M_{I_0,I_0}(q) \;=\; \det M_{I_1,I_1}(q) \;=\; +2 q^{18}(q^2 - 1)^6,
\]
\[
\det M_{I_0,I_1}(q) \;=\; \det M_{I_1,I_0}(q) \;=\; +2 q^{24}(q^2 - 1)^6.
\]
Over any field $K$ and any $q \in K \setminus \{0,+1,-1\}$, these four determinants are nonzero if and only if $\operatorname{char}(K) \neq 2$.
\end{enumerate}
Summing via Lemma~\ref{lem:block-decomp} yields~\eqref{eq:n6-dim}, and Lemma~\ref{lem:border-catalecticant} with $\binom{6}{3} = 20$ gives $\bChowRank_K(P_6^{(q)}) \ge \lceil 656 / 20 \rceil = 33 > 32 = 2^5$ over every field $K$.
\end{proof}

\subsection*{Limitations and open problems}

Three concrete open questions arise directly from our boundaries. First, while Theorem~\ref{thm:superexp-chow}(a) matches the $\frac{1}{2} n \log_2 n$ leading exponent of the ordinary partial-derivative (catalecticant) lower-bound ceiling $\binom{n}{k}^2 k! / \binom{n}{k} = \binom{n}{k} k!$ at $k = \lfloor n/2 \rfloor$, the grouping factor $(L!)^g$ incurs a secondary loss of $\frac{1}{2} n \log_2 \log_2 n$. Can a sharper guard or multi-block construction eliminate the $\log_2 \log_2 n$ loss to reach $\log_2 \bChowRank_K(P_n^{(q)}) \ge \frac{1}{2} n \log_2 n - O(n)$ over arbitrary fields, and where does the true asymptotic growth of $\ChowRank_K(P_n^{(q)})$ lie between $2^{\frac{1}{2} n \log_2 n - o(n \log n)}$ and the trivial upper bound $n! = 2^{n \log_2 n - O(n)}$?

Second, Proposition~\ref{prop:n6-exact} separates $P_6^{(q)}$ from $2^5$ over every field (including characteristic $2$), leaving both the small orders $n \in \{3,4,5\}$ and the intermediate window $7 \le n \le 96$ between Proposition~\ref{prop:n6-exact} and Corollary~\ref{cor:finite-thresholds}: what are the exact border and ordinary Chow ranks of $P_n^{(q)}$ for $n \in \{3,4,5\}$, and what is the minimal order $n \le 100$ at which $\bChowRank_K(P_n^{(q)}) > 2^n - 1$ in characteristic $2$?

Third, our diagonalization factors $(q^2 - 1)^k$ vanish identically at $q = +1$ ($\perm_n$) and $q = -1$ ($\det_n$), reflecting geometrically why ordinary partial-derivative flattenings cannot bridge the $\sqrt{n}$ gap to $2^{n-1}$ at $q = +1$ (see~\cite{Xu2026Prior,Xu2026LargeN} for non-catalecticant methods in small and sufficiently large orders). A natural open question is whether the $(q-1)$-adic Smith normal form of $M_{I,J}(q)$ over $K[[q-1]]$---capturing higher-order jets of $P_n^{(q)}$ at $q = +1$---yields any new deformation obstruction for $\perm_n$ itself.

\begin{remark}[Reproducibility and companion verification]
The proofs of Theorems~\ref{thm:grouped-interlacing} and~\ref{thm:superexp-chow}, Proposition~\ref{prop:collapse-k2}, and the analytic tails $n \ge 560$ (Corollary~\ref{cor:finite-thresholds}) and $n \ge 426$ (Remark~\ref{rem:single-block}) are completely self-contained and computer-free. The finite range $3 \le n \le 559$ of Corollary~\ref{cor:finite-thresholds} and Remark~\ref{rem:single-block}, together with the $400$-block symbolic $\mathbb{Z}[q]$-certificate proof of Proposition~\ref{prop:n6-exact}, are verified by the standalone pure-Python exact-arithmetic script \texttt{anc/verify\_quantum\_qperm.py}, bundled with the source archive and mirrored upon release at
\begin{center}
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.
\end{center}
Running it offline with standard-library exact integer, rational, and $\mathbb{Z}[q]$-polynomial arithmetic (no floating-point operations) verifies: (i) full symbolic $\mathbb{Z}[q]$ grouped interlacing guard diagonalization~\eqref{eq:grouped-diag} (including direct reconstruction of $E(\rho)$ and exact polynomial comparison against the raw matching sum at $(2,2,10)$) for $(g,L,n) \in \{(3,1,9),(2,2,10),(2,2,11),(2,3,14),(1,4,9)\}$; (ii) symbolic $D^\pm$ micro-box diagonalization for $k \in \{1,2,3,4\}$ ($n \in \{3,6,9,12\}$) and the multiparameter $(q,\mathbf{t})$-descent-weighted diagonalization at $n = 6, k = 2$; (iii) raw-derivative dimensions at $q \in \{0,+1,-1\}$ ($n \in \{3,4,5\}$) and second-order dimensions~\eqref{eq:dim-k2} ($n \in \{3,4,5,6\}$ over $\mathbb{Q}$, $\mathbb{Q}(\zeta_3)$, $\mathbb{F}_4$, $\mathbb{F}_5$); (iv) the complete $400$-block symbolic $\mathbb{Z}[q]$ proof of Proposition~\ref{prop:n6-exact} (verifying the exact block-rank histogram, the four drop blocks, and exponents $18, 24$, plus concrete field cross-checks over $\mathbb{Q}$, $\mathbb{Q}(\zeta_3)$, $\mathbb{F}_4$, $\mathbb{F}_5$, $\mathbb{F}_7$, $\mathbb{F}_8$, $\mathbb{F}_9$); and (v) all finite integer thresholds across $3 \le n \le 560$ ($n_0 = 97$, $n_{\mathrm{Ryser}} = 100$, single-block $S(n)$ first crossing $420$, strict dips $421,422,425$, permanent exceedance $426$, exact rational verification of $T(n+3)/T(n) > 8$ at the three base orders $n \in \{426, 427, 428\}$, and the $n = 560$ analytic anchor).
\end{remark}

\section*{Provenance}

The author conceived and formulated this work, established the mathematical objectives and theorem scope, directed the proof strategy and revision decisions throughout, independently verified all proofs and computational certificates, and holds sole authorship and full scientific responsibility for the manuscript and its disclosures. Within this author-directed program, OpenAI Codex and Google Gemini were used as subordinate assistants for exploratory algebra, verification scripting, and exposition editing; all proofs and the standalone exact script (\texttt{anc/verify\_quantum\_qperm.py}) are self-contained and require no AI invocation to verify; the script is bundled with the source archive and mirrored at
\begin{center}
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.
\end{center}

\end{document}